\documentclass[11pt]{amsart}
\usepackage{lmodern}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdftitle={Maximum and second-largest odd-union antichains of subspaces},
  pdfauthor={Yoshitsugu Kojima}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\F}{\mathbb F}
\newcommand{\cF}{\mathcal F}
\newcommand{\cL}{\mathcal L}
\newcommand{\cX}{\mathcal X}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\cT}{\mathcal T}
\newcommand{\cI}{\mathcal I}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cO}{\mathcal O}
\newcommand{\cB}{\mathcal B}
\newcommand{\cC}{\mathcal C}
\newcommand{\cU}{\mathcal U}
\newcommand{\cV}{\mathcal V}
\newcommand{\br}[1]{[#1]}
\newcommand{\gbinom}[2]{\genfrac{[}{]}{0pt}{}{#1}{#2}}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Prob}{Pr}

\begin{document}

\title[Odd-union antichains of subspaces]{Maximum and second-largest\\ odd-union antichains of subspaces}
\author{Yoshitsugu Kojima}
\thanks{ORCID: \href{https://orcid.org/0009-0001-7629-4055}{0009-0001-7629-4055}.
The proofs and the text were generated primarily by AI systems; see Section~\ref{sec:production}.}
\date{25 December 2026}

\begin{abstract}
Let $V$ be an $n$-dimensional vector space over the field with $q$ elements, let $d\ge 1$, and
let $n>2d+1$. We consider antichains $\cF$ of subspaces of $V$ such that $\dim(A+B)\le 2d+1$ for
all $A,B\in\cF$. The maximum size of such a family is known to be the number $N$ of
$d$-dimensional subspaces of $V$. We determine all families of size $N$: they are the family of
all $d$-dimensional subspaces, and the families obtained from it by replacing the
$d$-dimensional subspaces of a fixed $(2d+1)$-dimensional subspace $S$ by the
$(d+1)$-dimensional subspaces of $S$. This confirms an expectation of Shan and Zhou. We also show
that a family contained in no maximum family has at most $N-q(q^d-1)/(q-1)$ members, and we
determine all families attaining this bound. There are two types. The bound is the one
conjectured by Shan and Zhou, but the second type shows that the uniqueness clause of their
conjecture is false for all $q$, $d$ and $n>2d+1$. The main results have been formalized in Lean~4.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $q$ be a prime power, let $V$ be a vector space of dimension $n$ over $\F_q$, and let
$\cL_i(U)$ denote the set of $i$-dimensional subspaces of a space $U$. A family $\cF$ of subspaces
of $V$ is an \emph{antichain} if no member contains another, and it is \emph{$s$-union} if
$\dim(A+B)\le s$ for all $A,B\in\cF$, the case $A=B$ included.

Throughout, $d\ge1$ and $n>2d+1$, and we study the odd case $s=2d+1$. We call a
$(2d+1)$-union antichain in $V$ a \emph{valid} family. A valid family of the largest possible
size is called \emph{maximum}. We write
\[
 \br j=\frac{q^j-1}{q-1},\qquad L=\br d,\qquad P=\br{d+1},\qquad D=P-1=qL,\qquad
 N=|\cL_d(V)|=\gbinom nd_q .
\]
Thus $\br j$ is the number of $1$-dimensional subspaces, and also of hyperplanes, of a
$j$-dimensional space, and
\begin{equation}\label{eq:qd}
 q^d=P-L=(q-1)L+1\ge L+1 .
\end{equation}

\subsection*{Known results}
Shan and Zhou \cite[Theorem 1.4]{ShanZhou} quote from Frankl \cite[Theorem 3.5]{Frankl} that an
$s$-union antichain in $V$ with $2\le s<n$ has at most $\gbinom{n}{\lfloor s/2\rfloor}_q$ members;
for $s=2d+1$ this is $N$. They determine the maximum and the second-largest families for $s=n$ and
for even $s<n$. For $s=2d+1<n$ they prove \cite[Theorem 1.6(i)]{ShanZhou} that a maximum family is
either $\cL_d(V)$ or of the form $\cX\cup(\cL_d(V)\setminus\partial\cX)$ with
$\cX\subseteq\cL_{d+1}(V)$ and $|\partial\cX|=|\cX|$, where
\[
 \partial\cX=\bigcup_{A\in\cX}\cL_d(A)
\]
is the shadow. In \cite[Section~5]{ShanZhou} they conjecture that in the second case $\cX$ is the
set of all $(d+1)$-dimensional subspaces of a $(2d+1)$-dimensional space. Their Conjecture~5.1
states that a valid family contained in no maximum family has at most $N-q\br d$ members, with
equality only for the families $\cB_A$ defined in \eqref{eq:B} below. Theorem, section and
conjecture numbers of \cite{ShanZhou} refer to the arXiv version.

\subsection*{Results}
We confirm the first conjecture and the bound in the second, and show that the uniqueness clause in
the second is false for all parameters considered.

\begin{theorem}\label{thm:max}
Every valid family has at most $N$ members. The valid families with $N$ members are exactly
$\cL_d(V)$ and the families
\begin{equation}\label{eq:O}
 \cO_S=\bigl(\cL_d(V)\setminus\cL_d(S)\bigr)\cup\cL_{d+1}(S),\qquad S\in\cL_{2d+1}(V).
\end{equation}
\end{theorem}

\begin{theorem}\label{thm:second}
Let $\cF$ be a valid family contained in no maximum family. Then
\begin{equation}\label{eq:second}
 |\cF|\le N-D=\gbinom nd_q-q\,\frac{q^d-1}{q-1}.
\end{equation}
The families attaining equality are exactly the following two types:
\begin{align}
 \cB_A&=\{A\}\cup\bigl(\cL_d(V)\setminus\cL_d(A)\bigr), & &A\in\cL_{d+1}(V);\label{eq:B}\\
 \cC_{S,R}&=\bigl(\cL_d(V)\setminus\cL_d(S)\bigr)\cup\{R\}\cup\{A\in\cL_{d+1}(S):R\not\le A\},
  & &S\in\cL_{2d+1}(V),\ R\in\cL_d(S).\label{eq:C}
\end{align}
No family is of both types.
\end{theorem}

\begin{corollary}\label{cor:conj}
For all $q$, all $d\ge1$ and all $n>2d+1$, the numerical bound in Conjecture~5.1 of
\cite{ShanZhou} holds, and its uniqueness clause fails.
\end{corollary}

\begin{example}\label{ex:small}
Let $q=2$, $d=1$, $n=4$, so that $N=15$ and $D=2$. A family $\cB_A$ consists of one
$2$-dimensional space and the $12$ one-dimensional spaces outside it. In $\cC_{S,R}$ there are the
$8$ one-dimensional spaces outside the $3$-dimensional space $S$, the space $R$, and the
$7-3=4$ two-dimensional subspaces of $S$ that do not contain $R$. Both families have $13$ members.
\end{example}

\begin{remark}
Inside $S$, the family $\cC_{S,R}$ is the antichain that Shan and Zhou denote by
$\mathcal A[2d+1,2d+1]$; it occurs in their Theorem~1.5(ii) as one of the two second-largest
antichains when there is no condition on sums.
\end{remark}

\subsection*{Outline}
If the upper layer $\cX\subseteq\cL_{d+1}(V)$ of a two-layer valid family is given, the family has
at most $N-(|\partial\cX|-|\cX|)$ members. The sum condition says that $\cX$ is intersecting. The
main step (Section~\ref{sec:gap}) is that $|\partial\cX|>|\cX|+D$ if $\cX$ is intersecting and
lies in no $(2d+1)$-dimensional space. Section~\ref{sec:inside} treats families inside a
$(2d+1)$-dimensional space, Section~\ref{sec:layers} removes all other dimensions, and
Section~\ref{sec:proof} completes the proofs. The known bound $N$ is not used; it is proved again.

\section{The shadow of an intersecting family}\label{sec:gap}

In this section $V$ may be any finite-dimensional space over $\F_q$, and $d\ge1$. The numbers $L$,
$P$, $D$ depend only on $q$ and $d$.

\begin{lemma}\label{lem:fixed}
Let $\cX\subseteq\cL_{d+1}(V)$ and let $W\le V$ satisfy $\dim W\le d$ and $C\cap W\ne0$ for all
$C\in\cX$. Let $Y_W(\cX)$ be the set of $d$-dimensional spaces $H$ for which there is $C\in\cX$ with
\begin{equation}\label{eq:drop}
 H\le C,\qquad C\cap W\not\le H .
\end{equation}
Then $q^d|\cX|\le L\,|Y_W(\cX)|$.
\end{lemma}

\begin{proof}
Count the pairs $(C,H)$ with $C\in\cX$, $\dim H=d$ and \eqref{eq:drop}. Given $C$, fix a
$1$-dimensional $\ell\le C\cap W$. Exactly $L$ of the $P$ hyperplanes of $C$ contain $\ell$, so
at least $P-L=q^d$ hyperplanes satisfy \eqref{eq:drop}. Given $H$, condition \eqref{eq:drop}
implies $C=H+(C\cap W)\le H+W$. Hence $C/H$ is a $1$-dimensional subspace of $(H+W)/H$, which has
dimension at most $d$, and there are at most $L$ choices for $C$.
\end{proof}

A family of subspaces is \emph{intersecting} if $A\cap B\ne0$ for all members $A,B$.

\begin{lemma}\label{lem:expand}
Let $\cX\subseteq\cL_{d+1}(V)$ be intersecting, and suppose that no $(2d+1)$-dimensional subspace
of $V$ contains all members of $\cX$. Then $q^d|\cX|\le L\,|\partial\cX|$.
\end{lemma}

\begin{proof}
For $H\in\partial\cX$ let $a_H$ be the number of members of $\cX$ containing $H$. If $a_H\le L$ for
all $H$, then counting pairs gives $P|\cX|\le L|\partial\cX|$, and $q^d\le P$. So assume that some
$R\in\partial\cX$ has $a_R>L$. If every member of $\cX$ meets $R$ nontrivially, apply
Lemma~\ref{lem:fixed} with $W=R$ and use $Y_R(\cX)\subseteq\partial\cX$.

Otherwise choose $A\in\cX$ with $A\cap R=0$ and put $S=A+R$, so $\dim S=2d+1$. We claim that
\begin{equation}\label{eq:localize}
 B\in\cX,\ B\cap R=0\quad\Longrightarrow\quad B\le S .
\end{equation}
Let $B$ be as in \eqref{eq:localize}. If $R\le C\in\cX$, then $C\cap B\ne0$ and $R\cap B=0$, so
$C=R+(C\cap B)\le B+R$; in the same way $C\le A+R=S$. If $B+R\ne S$, then
$T=S\cap(B+R)$ contains $R$, has dimension at most $2d$, and contains all members of $\cX$ that
contain $R$. Their number is then at most $\br{\dim T-d}\le L$, contrary to $a_R>L$. Hence
$B+R=S$, which proves \eqref{eq:localize}.

Let $\cI$ be the set of members of $\cX$ contained in $S$ and let $\cJ=\cX\setminus\cI$. By
hypothesis there is $B_0\in\cJ$. Put $W=B_0\cap S$. Then $\dim W\le d$. If $C\in\cI$, then
$C\cap B_0\le S$, so $C\cap W=C\cap B_0\ne0$. By \eqref{eq:localize} every $C\in\cJ$ satisfies
$C\cap R\ne0$. Lemma~\ref{lem:fixed} gives
\[
 q^d|\cI|\le L\,|Y_W(\cI)|,\qquad q^d|\cJ|\le L\,|Y_R(\cJ)| .
\]
All members of $Y_W(\cI)$ are contained in $S$. No member $H$ of $Y_R(\cJ)$ is contained in $S$:
if $C\in\cJ$ corresponds to $H$ and $H\le S$, then $C=H+(C\cap R)\le S$, a contradiction. So the
two sets are disjoint subsets of $\partial\cX$, and adding the inequalities proves the lemma.
\end{proof}

\begin{lemma}\label{lem:cs}
Let $\cX\subseteq\cL_{d+1}(V)$, $x=|\cX|>0$ and $y=|\partial\cX|$. Then $xP^2\le y(x+D)$.
\end{lemma}

\begin{proof}
With $a_H$ as above, $\sum_H a_H=xP$. Two distinct $(d+1)$-dimensional spaces have at most one
common $d$-dimensional subspace, so $\sum_H a_H^2\le xP+x(x-1)=x(x+D)$. By the Cauchy--Schwarz
inequality, $x^2P^2\le y\,x(x+D)$.
\end{proof}

We shall use the identity
\begin{equation}\label{eq:identity}
 x(D+1)^2-(x+D)^2=(x-1)(D^2-x).
\end{equation}

\begin{lemma}\label{lem:gap}
Let $\cX\subseteq\cL_{d+1}(V)$, $x=|\cX|>1$ and $y=|\partial\cX|$. If $q^dx\le Ly$, then $y>x+D$.
\end{lemma}

\begin{proof}
Suppose $y\le x+D$. By \eqref{eq:qd}, $(L+1)x\le q^dx\le Ly\le Lx+LD$, so $x\le LD<D^2$. By
Lemma~\ref{lem:cs}, $x(D+1)^2\le(x+D)^2$. This contradicts \eqref{eq:identity}, whose right-hand
side is positive for $1<x<D^2$.
\end{proof}

\section{Families inside a space of dimension \texorpdfstring{$2d+1$}{2d+1}}\label{sec:inside}

Let $\dim S=2d+1$, $\cU=\cL_{d+1}(S)$ and $\cV=\cL_d(S)$. Each member of $\cU$ contains $P$ members
of $\cV$, and each member of $\cV$ lies in $P$ members of $\cU$, because the quotient has dimension
$d+1$. Hence $|\cU|=|\cV|$; denote this number by $M$.

\begin{lemma}\label{lem:cross}
Let $\cX\subseteq\cU$ and $\cZ\subseteq\cV$ be nonempty, and suppose that no member of $\cZ$ is
contained in a member of $\cX$. Then $|\cX|+|\cZ|\le M-D$. If equality holds, then one of the two
families has exactly one member, and the other consists of all spaces in $\cV$, respectively
$\cU$, that are not incident with it.
\end{lemma}

This also follows from \cite[Theorem 1.5(ii)]{ShanZhou}. We give a direct proof.

\begin{proof}
Let $x=|\cX|$, $z=|\cZ|$ and $e=|\partial\cX|-x$. Counting incident pairs gives
$Px\le P|\partial\cX|$, so $e\ge0$. We first show
\begin{equation}\label{eq:average}
 x(M-x)\le dMe .
\end{equation}

Let $A,B\in\cU$. Then $\dim(A\cap B)\ge1$. If $A\ne B$, choose a hyperplane $H$ of $A$ containing
$A\cap B$ and a vector $v\in B\setminus A$, and let $A'=H+\langle v\rangle$. Then $A'\in\cU$ and
$\dim(A'\cap B)>\dim(A\cap B)$. Repeating this, we get a sequence $A=A_0,A_1,\dots,A_m=B$ in $\cU$
with $m\le d$, and spaces $H_i\in\cV$ with $H_i\le A_i\cap A_{i+1}$. Fix one such sequence for every
ordered pair $(A,B)$.

A \emph{flag} is a pair $(H,C)$ with $H\in\cV$, $C\in\cU$ and $H\le C$. There are $MP$ flags. Call a
flag \emph{bad} if $H\in\partial\cX$ and $C\notin\cX$. Since every flag with $C\in\cX$ has
$H\in\partial\cX$, there are $P|\partial\cX|-Px=Pe$ bad flags. The group $\GL(S)$ is transitive on
flags. So if $g\in\GL(S)$ is chosen uniformly at random, then each flag $(gH_i,gA_{i+1})$ is
uniformly distributed and is bad with probability $e/M$. If $gA\in\cX$ and $gB\notin\cX$, then for
some $i$ we have $gA_i\in\cX$ and $gA_{i+1}\notin\cX$, and then $(gH_i,gA_{i+1})$ is bad. Therefore
\[
 \Prob(gA\in\cX,\ gB\notin\cX)\le \frac{de}{M}.
\]
Sum this over all $M^2$ ordered pairs $(A,B)$. For each fixed $g$ exactly $x(M-x)$ pairs have the
property on the left, so $x(M-x)\le M^2\cdot de/M$, which is \eqref{eq:average}.

If $x=1$, then $\cZ$ avoids the $P$ members of $\cV$ contained in the member of $\cX$, so
$x+z\le1+M-P=M-D$, with equality only if $\cZ$ consists of all other members of $\cV$. The case $z=1$
is the same with inclusion reversed. Let $x,z>1$ and suppose that $E=M-x-z$ satisfies $E\le D$. We
derive a contradiction, which shows $x+z<M-D$ in this case.

Since $\partial\cX\cap\cZ=\varnothing$, we have $|\partial\cX|\le M-z=x+E\le x+D$. Lemma~\ref{lem:cs}
gives $x(D+1)^2\le(x+D)^2$, and \eqref{eq:identity} gives $x\ge D^2$. The proof of
Lemma~\ref{lem:cs} applies also to $\cZ$ and the set of members of $\cU$ containing a member of
$\cZ$: each member of $\cZ$ lies in $P$ members of $\cU$, and two distinct members lie in at most one
common member of $\cU$. That set has at most $M-x=z+E\le z+D$ members, so $z\ge D^2$ as well.
The left-hand side of \eqref{eq:average} is positive, so $e\ge1$; moreover
$e=|\partial\cX|-x\le E\le D$. Hence $M-x=z+E>D^2$ and
\[
 \frac{M}{x(M-x)}=\frac1x+\frac1{M-x}<\frac2{D^2}.
\]
As $D=q\br d\ge2d$, we obtain
\[
 \frac{x(M-x)}{M}>\frac{D^2}2\ge dD\ge de,
\]
contrary to \eqref{eq:average}.
\end{proof}

\section{Reduction to two layers}\label{sec:layers}

Let $M_*$ be the maximum size of a valid family in $V$. We do not assume that its value is known.

\begin{lemma}\label{lem:layers}
Let $\cF$ be a valid family with $|\cF|+D\ge M_*$. Then every member of $\cF$ has dimension $d$ or
$d+1$.
\end{lemma}

\begin{proof}
\emph{Upper layers.} Let $p$ be the largest dimension of a member of $\cF$, suppose $p>d+1$, and let
$\cT$ be the set of members of dimension $p$. Fix $A_0\in\cT$ and a hyperplane $W$ of $A_0$. For
$C\in\cT$,
\[
 \dim(C\cap W)\ge p+(p-1)-(2d+1)\ge2 .
\]
Let $\partial\cT$ be the set of $(p-1)$-dimensional subspaces of members of $\cT$. We apply the
results of Section~\ref{sec:gap} with $p-1$ in place of $d$. If $|\cT|>1$, Lemmas~\ref{lem:fixed}
and~\ref{lem:gap} give $|\partial\cT|>|\cT|+q\br{p-1}$. If $|\cT|=1$, then
$|\partial\cT|=\br p=|\cT|+q\br{p-1}$. In both cases
\[
 |\partial\cT|-|\cT|\ge q\br{p-1}>q\br d=D .
\]
Let $\cF'=(\cF\setminus\cT)\cup\partial\cT$. A member of $\partial\cT$ is a proper subspace of a
member of $\cF$, so it is not in $\cF$, and $|\cF'|>|\cF|+D\ge M_*$. We show that $\cF'$ is valid,
which is a contradiction. The sum condition holds since every member of $\partial\cT$ is contained in
a member of $\cT$. Let $A\in\cF\setminus\cT$ and $H\in\partial\cT$ with $H\le C\in\cT$. If $A\le H$,
then $A\le C$, which is impossible. If $H\le A$, then $\dim A\le p-1$ gives $A=H\le C$, again
impossible. So $\cF'$ is an antichain.

\emph{Lower layers.} Now all dimensions are at most $d+1$. Let $p$ be the smallest dimension of a
member, suppose $p<d$, let $\cT$ be the set of members of dimension $p$, and let $\cT^+$ be the set of
$(p+1)$-dimensional subspaces of $V$ containing a member of $\cT$. Each member of $\cT$ lies in
$\br{n-p}$ members of $\cT^+$. Since $n\ge2d+2$ and $p\le d-1$,
\[
 \br{n-p}\ge\br{d+3}\ge2P .
\]
Each member of $\cT^+$ contains at most $\br{p+1}\le P$ members of $\cT$. Hence
$|\cT^+|\ge2P$ and $|\cT^+|\ge2|\cT|$, so $|\cT^+|-|\cT|\ge\frac12|\cT^+|\ge P>D$. Let
$\cF'=(\cF\setminus\cT)\cup\cT^+$. A member of $\cT^+$ properly contains a member of $\cF$, so it is
not in $\cF$, and $|\cF'|>M_*$. Again $\cF'$ is valid. Members of $\cT^+$ have dimension at most $d$ and
all members of $\cF'$ have dimension at most $d+1$, which gives the sum condition. Let
$A\in\cF\setminus\cT$ and $\cT\ni C\le H\in\cT^+$. If $H\le A$, then $C\le A$, which is impossible.
If $A\le H$, then $\dim A\ge p+1$ gives $A=H\ge C$, again impossible. This contradiction completes
the proof.
\end{proof}

\section{Proof of the theorems}\label{sec:proof}

We first check the families in the theorems.

\begin{lemma}\label{lem:check}
The families $\cL_d(V)$ and $\cO_S$ are valid and have $N$ members. The families $\cB_A$ and
$\cC_{S,R}$ are valid, have $N-D$ members, and are contained neither in $\cL_d(V)$ nor in any
$\cO_T$. No $\cB_A$ is equal to a $\cC_{S,R}$.
\end{lemma}

\begin{proof}
All members have dimension $d$ or $d+1$, so the sum condition only has to be checked for two members
of dimension $d+1$; if there are two such members, both lie in the $(2d+1)$-dimensional space $S$.
In each family no $d$-dimensional member lies in a $(d+1)$-dimensional member: for $\cO_S$ and
$\cC_{S,R}$, the $d$-dimensional members other than $R$ are not contained in $S$, and
$R$ lies in no $(d+1)$-dimensional member of $\cC_{S,R}$ by definition. So the families are
antichains.

The size of $\cO_S$ is $N-M+M=N$, and $|\cB_A|=1+N-P=N-D$. The family $\cC_{S,R}$ arises from
$\cO_S$ by removing the $P$ members of $\cL_{d+1}(S)$ that contain $R$ and adding $R$, so it also has
$N-P+1=N-D$ members.

Next, $M-P\ge q^{d+1}$. Indeed, let $A\in\cL_{d+1}(S)$. There are
$\br{2d+1}-\br{d+1}=q^{d+1}\br d$ one-dimensional subspaces of $S$ outside $A$. Each lies in some
$d$-dimensional subspace of $S$, which is then not contained in $A$, and each such space contains at
most $\br d$ of them. So at least $q^{d+1}$ of the $M$ members of $\cL_d(S)$ are not among the $P$
hyperplanes of $A$.

Hence $\cB_A$ and $\cC_{S,R}$ contain $1$ and $M-P\ge4$ members of dimension $d+1$, respectively. So
they are different, and they are not contained in $\cL_d(V)$. They contain $N-P$ and $N-M+1$ members
of dimension $d$. Both numbers are larger than $N-M$, the number of $d$-dimensional members of
$\cO_T$, so they are not contained in $\cO_T$.
\end{proof}

\begin{lemma}\label{lem:class}
Let $\cF$ be a valid family with $|\cF|+D\ge M_*$. Then $\cF$ is contained in $\cL_d(V)$ or in some
$\cO_S$, or $\cF$ is one of the families $\cB_A$, $\cC_{S,R}$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:layers}, $\cF$ is the union of a set $\cX\subseteq\cL_{d+1}(V)$ and a subset of
$\cL_d(V)\setminus\partial\cX$. Let $x=|\cX|$ and $y=|\partial\cX|$. Since $M_*\ge N$ by
Lemma~\ref{lem:check},
\begin{equation}\label{eq:near}
 N-D\le|\cF|\le N+x-y,\qquad\text{so}\qquad y\le x+D .
\end{equation}

If $x=0$, then $\cF\subseteq\cL_d(V)$. If $x=1$, then $y=P=x+D$, so equality holds throughout
\eqref{eq:near}. Therefore $\cF$ contains all of $\cL_d(V)\setminus\partial\cX$, and $\cF=\cB_A$ with
$\cX=\{A\}$.

Let $x>1$. For $A,B\in\cX$ we have $\dim(A\cap B)=2d+2-\dim(A+B)\ge1$, so $\cX$ is intersecting. By
\eqref{eq:near} and Lemmas~\ref{lem:expand} and~\ref{lem:gap}, there is a $(2d+1)$-dimensional space
$S$ with $\cX\subseteq\cL_{d+1}(S)$. Let $\cZ=\cL_d(S)\setminus\partial\cX$. If $\cZ=\varnothing$,
then no $d$-dimensional member of $\cF$ lies in $S$, and $\cF\subseteq\cO_S$.

If $\cZ\ne\varnothing$, Lemma~\ref{lem:cross} gives $x+(M-y)\le M-D$, that is, $y\ge x+D$. So
$y=x+D$, and equality holds throughout \eqref{eq:near} and in Lemma~\ref{lem:cross}. Hence $\cF$ contains
all of $\cL_d(V)\setminus\partial\cX$. As $x>1$, Lemma~\ref{lem:cross} gives $\cZ=\{R\}$ for some
$R\in\cL_d(S)$ and $\cX=\{A\in\cL_{d+1}(S):R\not\le A\}$. Now
$\cL_d(V)\setminus\partial\cX=(\cL_d(V)\setminus\cL_d(S))\cup\{R\}$, and $\cF=\cC_{S,R}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:max}]
Let $\cF$ be a maximum family, so $|\cF|=M_*\ge N$. By Lemma~\ref{lem:check}, $\cB_A$ and
$\cC_{S,R}$ have fewer than $N$ members. Lemma~\ref{lem:class} therefore shows that $\cF$ is
contained in $\cL_d(V)$ or in some $\cO_S$. These have $N$ members, so $M_*=N$ and $\cF$ is equal
to one of them. Conversely, they are valid and have $N$ members.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:second}]
Let $\cF$ be a valid family contained in no maximum family, and suppose $|\cF|\ge N-D$. Since
$M_*=N$, Lemma~\ref{lem:class} applies. By Theorem~\ref{thm:max}, $\cL_d(V)$ and the $\cO_S$ are
maximum families, so $\cF$ is some $\cB_A$ or $\cC_{S,R}$, and $|\cF|=N-D$ by
Lemma~\ref{lem:check}. This proves \eqref{eq:second} and one direction of the equality statement. The
converse and the last assertion follow from Lemma~\ref{lem:check} and Theorem~\ref{thm:max}.
\end{proof}

Corollary~\ref{cor:conj} follows, since the families $\cC_{S,R}$ exist for all these parameters.

\section{Formal verification}\label{sec:lean}

\begin{sloppypar}
Theorems~\ref{thm:max} and~\ref{thm:second} and Corollary~\ref{cor:conj}, except for the last
sentence of Theorem~\ref{thm:second}, have been formalized in Lean~4 with Mathlib. The source is available at
\begin{center}
\url{https://github.com/YK-math/odd-union-antichains}
\end{center}
(commit \texttt{3ba1c0fbaf11ac2680028417517f4a68509a70f2}). This commit is registered in the
Palomar registry as \mbox{PALOMAR-2026-12-25-000120}.
The theorem \texttt{SZ.extremal\_\allowbreak classification} contains the two bounds and the two
classifications, and \texttt{SZ.conjecture\_\allowbreak uniqueness\_\allowbreak fails} gives the failure of the uniqueness
clause. In the formal statement the bound \eqref{eq:second} is written as $|\cF|+q\br d\le N$, and
the lower layer of $\cC_{S,R}$ is described as the set of $d$-dimensional subspaces contained in no
member of the upper layer. This is the same family: if $H\in\cL_d(S)$ and $H\ne R$, then at most one of
the $P\ge2$ members of $\cL_{d+1}(S)$ containing $H$ also contains $R$, so $H$ lies in a member of the
upper layer. The proofs use only the standard axioms \texttt{propext}, \texttt{Quot.sound} and
\texttt{Classical.choice}, and contain no \texttt{sorry}; the file \texttt{Challenge.lean} only
lists the statements, with \texttt{sorry} in place of the proofs. The last sentence of
Theorem~\ref{thm:second}, that no family is of both types, is proved only in this paper; the formal
statement gives an equality family that is not of type \eqref{eq:B}. Example~\ref{ex:small}, the remarks and the account of
the literature are not part of the formalization either.
\end{sloppypar}

\section{Scope, literature and production}\label{sec:production}

Only the odd case $s=2d+1<n$ with $d\ge1$ is treated.

The statements about earlier work rely on the arXiv version of \cite{ShanZhou}. The published version
was not compared with it, and \cite{Frankl} was not consulted directly; its Theorem~3.5 is cited as
quoted in \cite{ShanZhou}. A limited search in December 2026 (arXiv, Zenodo, zbMATH Open, and the
papers listed by OpenAlex and Semantic Scholar as citing \cite{ShanZhou}) found no earlier proof of
the classifications in Theorems~\ref{thm:max} and~\ref{thm:second} or of the bound
\eqref{eq:second}, and no earlier counterexample to the uniqueness clause. The search of zbMATH Open was made after
the commit cited in Section~\ref{sec:lean}, whose documentation does not include it. One of the citing papers
was available only as a bibliographic record. No claim of priority is made.

The mathematical argument, an informal note and the original Lean code were generated with the AI
system Astra~6.3 at the request of the author. Claude Opus~5.6 (Anthropic) checked the argument,
ported the Lean code to current versions of Lean and Mathlib, and wrote this paper from that
material. No human expert has checked the work, and it has not been peer reviewed.

\end{document}